\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.34in,vmargin=1.2in,headheight=14pt]{geometry}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={A missing power sum and trace bounds for two-copy quantum cloning}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\cT}{\mathcal T}
\newcommand{\cM}{\mathcal M}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathbf 1}
\title[A missing power sum and trace bounds]{A missing power sum and trace bounds\\
for two-copy quantum cloning}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
Two multisets of nonnegative numbers agree on the power sums of
orders zero through $m$, with a single exception at a fixed positive
order $r$. We prove that a fixed relative discrepancy at order $r$
requires and permits a total of order $m^{2r+1}$ entries. We apply
the result with $r=4$ to a one-sided estimate in the four-setting
formulation of two-copy quantum cloning. We construct inputs of
dimension $O(m^9)$ on which two lists of five matrices have identical
traces of every word of length at most $m$, yet the estimate exceeds
its target by more than $0.000095$. Thus no correction obtained by
taking the difference of a common function of the separate trace data can
prove the estimate at any fixed degree. The construction uses seven
small arrays and exact rational arithmetic. The value of the
unrestricted game remains open.
\end{abstract}
\maketitle

\section{A missing power sum}

For a finite multiset $A$ of nonnegative real numbers write
$P_k(A)=\sum_{x\in A}x^k$, counting multiplicities and setting
$0^0=1$. Suppose $A,B$ have equal sizes and equal power sums
through degree $m$, except at degree $r$. How large must the
multisets be if the missing power sums differ by a specified
fraction of their sum?

\begin{theorem}\label{thm:scalar}
Fix an integer $r\ge1$ and $0<\delta<1$. For integers $m\ge r$ let
$N_{r,\delta}(m)$ be the least $|A|+|B|$ such that
\begin{align}
 P_k(A)&=P_k(B) &&(0\le k\le m,\ k\ne r),\label{eq:equal}\\
 P_r(A)-P_r(B)&\ge\delta\big(P_r(A)+P_r(B)\big)>0.\label{eq:bias}
\end{align}
There are positive constants $c,C$ depending only on $r,\delta$
such that
\[
 c m^{2r+1}\le N_{r,\delta}(m)\le C m^{2r+1}.
\]
\end{theorem}

Recovery from prescribed power sums, including on the positive
orthant, has been studied by Mel\'anov\'a, Sturmfels and Winter
\cite{MSW}. Here our question is quantitative even for underdetermined
data. In the lower bound, removing the large entries by polynomial
zeros leaves a short interval on which one can concentrate a
polynomial at zero. For the upper bound we first represent coefficient
extraction by a signed measure. The number of copies of each atom
must be an integer. We use an equal-weight quadrature bound of Kane,
in the form given by Gilboa and Peled \cite{Kane,GP}, to handle
the conversion to unit weights.

Our application concerns a proposed proof of the cubic score
bound for two copies of the quantum cloning game. There one compares
two tuples of matrices by their separate trace words. A direct sum
can hide every discrepancy up to a prescribed degree while retaining
a fixed excess in a one-sided estimate. The proof of
Theorem~\ref{thm:trace} in Section~\ref{sec:apply} needs one input
with the fourth-order traces equal. Section~\ref{sec:data} gives it
using the integer data in the appendix. The sharp size estimate in
Theorem~\ref{thm:scalar} concerns the scalar step. We give a necessary
degree for the proposed method without claiming that this degree
suffices for it.

\section{Proof of Theorem~\ref{thm:scalar}}

\subsection{The lower bound}
Combine the multisets into a list $t_i$ of length $N$ with signs
$\eps_i=1$ on $A$ and $-1$ on $B$. By rescaling assume
$\sum_i t_i^r=1$. It is enough to consider $m\ge4r$.
Choose
\[
 a=(4/m)^{1/r},\qquad L=\lfloor m/(2r)\rfloor,\qquad
 R(x)=\prod_{t_i>a}(1-x/t_i).
\]
There are fewer than $m/4$ factors and $0\le R\le1$ on $[0,a]$.
Put
\[
 K\big(\sin^2(\theta/2)\big)
     =\frac1{L^2}\left|\sum_{j=0}^{L-1}e^{ij\theta}\right|^2.
\]
The right side is an even trigonometric polynomial of degree
$L-1$, hence $K$ is a polynomial in its argument of degree
at most $L-1$. The geometric sum gives $K(0)=1$ and
$0\le u K(u)\le L^{-2}$ on $[0,1]$.

The polynomial $p(x)=x^rR(x)K(x/a)^r$ has degree at most $m$
and its coefficient at $x^r$ is one. At each $t_i$ it vanishes
or has absolute value at most $a^r L^{-2r}$. Consequently
\[
 \delta\le\sum_i\eps_i t_i^r
   =\sum_i\eps_i p(t_i)
   \le \frac{4N}{m L^{2r}} .
\]
Since $L\ge m/(4r)$, this proves the lower bound.

\subsection{A signed representation of one coefficient}
For the rest of the proof fix $\eta>0$ so small that
$1+2\eta<1/\delta$.

\begin{lemma}\label{lem:coeff}
There is $b>0$, independent of $m$, such that every real polynomial
of degree at most $m$ satisfies
\begin{equation}\label{eq:coef}
 \big|[x^r]p\big|\le (1+\eta)
       \max_{0\le x\le m^2}\frac{|p(x)|}{x^r+b^r}.
\end{equation}
\end{lemma}

\begin{proof}
Normalize the maximum to one, excluding the zero polynomial.
Write $p=h+x^r q$ with $\deg h<r$ and put
$M=\max_{[0,m^2]}|q|$. We choose $0<b<u<1$ below.
On $[0,b]$ one has $|h|\le (2+M)b^r$. Interpolating $h(bx)$
at $r$ fixed distinct points in $[0,1]$ bounds its coefficients
by a constant depending only on $r$ times $(2+M)b^r$. Hence
\[
 |h(x)|\le C_r(2+M)b x^{r-1}\qquad (b\le x\le m^2)
\]
for a constant $C_r$ depending only on $r$. On $[u,m^2]$ this gives
\[
 |q(x)|\le 1+b/u+C_r(2+M)b/u.
\]

We recall the elementary bound $\norm{q'}_\infty\le4M$ on the full
interval. At any point, use the longer of the two subintervals
having that point as an endpoint. Map it linearly to $[-1,1]$
with the given point at $1$. The derivatives at $1$ of the
Lagrange cardinal polynomials for the nodes $\cos(j\pi/m)$,
$0\le j\le m$, have signs $(-1)^j$ by the product formula.
Their absolute sum is therefore $T_m'(1)=m^2$, by interpolation
of $T_m(\cos\theta)=\cos(m\theta)$. The affine map has slope
of absolute value at most $4/m^2$.

Comparing $q(x)$ with $q(u)$ for $x\in[0,u]$ now yields
\[
 (1-4u-C_r b/u)M\le 1+(1+2C_r)b/u.
\]
First take $u$ small enough that $(1-4u)^{-1}<1+\eta$, then take
$b/u$ sufficiently small. The left coefficient is positive and
the resulting upper bound for $M$ is at most $1+\eta$. This
bounds $|q(0)|$ as claimed.
\end{proof}

In $\R^{m+1}$ take the convex hull of the vectors
\[
 \pm\,\frac{(1,x,\ldots,x^m)}{x^r+b^r},\qquad 0\le x\le m^2.
\]
It is compact. By separation, \eqref{eq:coef} says that the
coordinate vector of index $r$, divided by $1+\eta$, belongs to
this hull. Carath\'eodory's theorem and absorption of the
denominators give at most $m+2$ nodes $x_j$ with real signed
weights $w_j$ satisfying
\begin{equation}\label{eq:measure}
 \sum_j w_j x_j^k=\id_{\{k=r\}}\quad(0\le k\le m),\qquad
 \sum_j |w_j|(x_j^r+b^r)\le1+\eta.
\end{equation}

\subsection{Unit weights}
We give the quadrature step, including its use with atoms.

\begin{lemma}\label{lem:unit}
Let $\rho$ be a finite positive measure on $[0,m^2]$. Write $\nu$
for the distribution of $m^2(1-\cos\theta)/2$ under the uniform
probability measure on $[-\pi,\pi]$. Suppose $B\ge4m$ and
$L=\rho([0,m^2])+B$ is an integer. Then there are $L$ points of
$[0,m^2]$, with repetitions allowed, such that the sum of their
$k$th powers is the $k$th moment of $\rho+B\nu$ for $0\le k\le m$.
\end{lemma}

\begin{proof}
Lift $\rho$ to the circle using the inverse map on $[0,\pi]$.
Approximate the lifted measure weakly by nonnegative continuous
densities of the same mass, for example by convolution with a
nonnegative approximate identity. Add $B/(2\pi)$ to each density
and call the result $W$. It has integral $L$.

By \cite[Proposition~2.1]{GP}, a form of
\cite[Proposition~20]{Kane}, a trigonometric quadrature of order
$m$ with $L$ equal weights exists provided
\[
 L>\frac{\int W}{2}\sup_p\frac{\int |p'|}{\int pW}
\]
where the integrals are over a full period and $p$ ranges over
nonzero nonnegative trigonometric polynomials of degree at most $m$.
Bernstein's $L^1$ inequality \cite[(6)]{GP} gives
$\int|p'|\le m\int p$. The right side is at most $L\pi m/B<L$.
Each weight is one. Pushing forward the nodes gives exactness for
ordinary polynomials of degree at most $m$. Passing to a convergent
subsequence of the $L$-tuples in the compact cube gives the claim
for the original measure.
\end{proof}

Put $T=10m^{2r+1}/\eta$. On the two signs take the measures
\[
 \rho_+=T\sum_{w_j>0} w_j\delta_{x_j},\qquad
 \rho_-=T\sum_{w_j<0} |w_j|\delta_{x_j}.
\]
They have the same mass $M$ by the order-zero identity in
\eqref{eq:measure}. Set $B=4m+\lceil M\rceil-M\in[4m,4m+1)$.
Lemma~\ref{lem:unit} gives one multiset of $M+B$ points for each
of $\rho_++B\nu$ and $\rho_-+B\nu$.

The background measures cancel in all differences. The signed
power sum of order $r$ is $T$ and every other required difference
vanishes. The unsigned sum of order $r$ is at most
\[
 T(1+\eta)+2Bm^{2r}\le T(1+2\eta)<T/\delta .
\]
Finally the total count is $T\sum_j|w_j|+2B\le
T(1+\eta)b^{-r}+2B$. This proves Theorem~\ref{thm:scalar}.

\subsection{An elementary construction without the size bound}
There is also a direct integer construction. Start with a single
positive term of value one. Choose an integer $q\ge2$. To cancel
order $k\ne r$, make one copy of the current list with all values
multiplied by $q$ and make $q^k$ unscaled copies. Give the two parts
opposite overall signs, retaining the old signs in the part with
the larger total $r$th power. The two contributions at order $k$
cancel and every previous cancellation persists. At order $r$
the part with reversed signs has fraction
\[
 \frac{\min(q^k,q^r)}{q^k+q^r}\le\frac1q
\]
of the new mass. Thus the fraction carried by negative signs
increases by at most $1/q$ per step. After the $m$ cancellations
required in \eqref{eq:equal}, this fraction is at most $m/q$.
In particular $q\ge\lceil 2m/(1-\delta)\rceil$ suffices for
\eqref{eq:bias}. The integer construction will also serve as a separate formal check
of the degree obstruction below.

\section{The cloning game and a one-sided estimate}\label{sec:game}

The referee holds two qubits $R_1,R_2$ of an arbitrary state shared
with Alice and Bob. The players have arbitrary finite local spaces.
They receive the same uniform independent pair of bits $x_1,x_2$
and respond by local channels without communication. Each channel
returns two qubits and may depend on both bits. For $x_j=0$ the
referee tests $R_j$ with Alice's $j$th output, and for $x_j=1$
with Bob's. Both projections onto
$(|00\rangle+|11\rangle)/\sqrt2$ must succeed.

Let $\omega_2$ be the supremal probability of success. The game
was introduced by Colisson Palais, Escol\`a-Farr\`as and Speelman
\cite{CES}. Naig and Fenner \cite{NF} gave
\[
 \frac{5+\sqrt{17}}{16}\le\omega_2\le\frac{11+\sqrt{65}}{32}.
\]
The bounds relevant here are
\begin{equation}\label{eq:status}
 \frac{4+s}{16}\le\omega_2<\frac{718612173}{1250000000},
 \qquad s^3-2s^2-17s+2=0,\qquad 5<s<6 .
\end{equation}
Xiang \cite{Xiang} and Patel \cite{Patel} obtained the cubic score.
Peng \cite{Binary} credits skippyssk with the three-cycle
construction. The strict upper bound is from \cite{Proj}. The
polynomial is strictly increasing on $[5,\infty)$ and changes sign
on $[5,6]$. The exact value is open.

\subsection{The four-setting test}
We use the four-setting criterion of \cite[Section~3]{Schmidt},
with the normalization of \cite[Section~1]{Match}.
All matrices in this formulation are real. Put
$S=J-2I_4$, with $J$ the all-ones matrix, and $H=S/2$.
Positions and settings run from $1$ to $4$. Let $X$ be nonnegative
diagonal of size $n$, with $\Tr X^2=1$. Alice has four isometries
$U_i$ from $\R^n$ to a common space with orthogonal projections
$P_{kt}$ summing to the identity, for signs $t\in\{1,-1\}$.
Bob has analogous isometries $V_j$ and projections $Q_{lu}$.
Projections may vanish. Write
\begin{align*}
 A_i&=U_i^\top\Big(\sum_{kt}tS_{ik}P_{kt}\Big)U_i,&
 B_j&=V_j^\top\Big(\sum_{lu}uS_{jl}Q_{lu}\Big)V_j,\\
 K&=\tfrac14\sum_iU_i,& L&=\tfrac14\sum_jV_j,\\
 \kappa&=\tfrac18\sum_{ij}S_{ij}\Tr(A_iXB_jX),&
 d&=\frac{8}{s-1}.
\end{align*}
Use the set $\cM$ of matched pairs $(a,b)=((k,t),(l,u))$ with
$tuS_{lk}=1$. Define the matrices
\[
 T_{ab}=P_{kt} K X V_k^\top Q_{lu},\qquad
 T'_{ab}=P_{kt} U_l X L^\top Q_{lu}
\]
and the sums of squared Hilbert--Schmidt norms
\[
 p_A=\sum_{\cM}\norm{T_{ab}}^2,\qquad
 p_B=\sum_{\cM}\norm{T'_{ab}}^2,\qquad
 \Delta=\sum_{\cM}\norm{T_{ab}-T'_{ab}}^2.
\]
The criterion for $\omega_2\le(4+s)/16$ is
\begin{equation}\label{eq:full}
 \kappa+\frac d2(p_A+p_B)-\frac{d}{2(s+1)}\Delta
       \le s/2\qquad\text{for every array}.
\end{equation}
To check the sign convention, the symmetric character table
$\chi$ of \cite{Schmidt} has positive first row and column, with
the remaining diagonal positive and the other entries negative.
For $E=\diag(1,-1,-1,-1)$ we have $S=E\chi(-E)$.
Multiply Alice's output sign in position $k$ by $-E_{kk}$ and
Bob's in position $l$ by $E_{ll}$. This preserves the matches.
The two changes on the observed contractions exactly cancel
the changes on the correlation signs. A singular value decomposition
gives the choice of $X$, allowing padding with zero entries.
Isometries can be completed on enlarged inputs.

For each fixed $k,t$, summing Bob's matching projections at
setting $k$ and pulling back gives $(I+tB_k)/2$. It follows that
\begin{equation}\label{eq:bonus}
 p_A=\tfrac12\Tr(K^\top K X^2)+\tfrac12\sum_j
 \Tr\big(K^\top(P_{j,+}-P_{j,-})K X B_j X\big).
\end{equation}
For this formula Bob's $B_j$ can be arbitrary symmetric contractions.
For instance fix a position $l$. At setting $j$ send a vector
into the two sign spaces there by the two maps
$\big((I+uS_{jl}B_j)/2\big)^{1/2}$, $u=\pm1$. They give an
isometry with the desired compression. Thus data for
\eqref{eq:bonus} can always be completed to an array.

\subsection{What a trace correction would prove}
Set
\[
 F_A=\kappa+d p_A-s/2,\qquad F_B=\kappa+d p_B-s/2.
\]
A sufficient condition for \eqref{eq:full} is a bound
\begin{equation}\label{eq:pot}
 F_A+\Lambda(A,X)-\Lambda(B,X)\le0
\end{equation}
for every array. Indeed interchange the players and average the
two inequalities. This gives $(F_A+F_B)/2\le0$, leaving the
nonpositive last term in \eqref{eq:full} available.
The uncorrected one-sided bound fails already on a rank-one
input \cite[Section~3]{Schmidt}.

We ask whether a correction can be found from separate traces.
Let $D=X^{1/2}$. Define $\cT_m(A,X)$ as the ordered list of all
traces of words of lengths $1,\ldots,m$ in the five letters
\begin{equation}\label{eq:letters}
 D,\qquad D^{1/2}A_iD^{1/2}\quad(1\le i\le4).
\end{equation}
This choice allows each word to scale according to its length.
In particular the fourth-order words include $\Tr(A_i X A_j X)$.
We allow $\Lambda(A,X)$ to be any function of $\cT_m(A,X)$,
$n$ and the entire common matrix $X$. The function need not be
continuous or polynomial. This is a different test from the
selection of matrix prices in \cite{Reg}, which concerns smooth
dependence on the amplitudes of orthogonal records.

\section{Transferring the discrepancy to trace data}\label{sec:apply}
\begin{theorem}\label{thm:trace}
There is a constant $C$ such that for every $m\ge4$ and every
$n\ge C m^9$ some array with input dimension $n$ satisfies
\begin{equation}\label{eq:over}
 \cT_m(A,X)=\cT_m(B,X),\qquad F_A>95/10^6 .
\end{equation}
In particular a rule of the stated kind giving \eqref{eq:pot}
in every input dimension $n$ must use degrees $m(n)=\Omega(n^{1/9})$.
\end{theorem}

This conclusion is about the one-sided proof method. Traces of
mixed words in both players' matrices, or other weightings of the
observables by powers of $X$, are outside its scope. The excess
in \eqref{eq:over} is in the units of \eqref{eq:pot}. It supplies
no increase in the game score.

We will prove the following finite assertion in
Section~\ref{sec:data}.
\begin{proposition}\label{prop:base}
There is an array of input dimension $3648$ with equality of
all ordered traces of length exactly four in \eqref{eq:letters}
and their Bob counterparts, and with $F_A>95598/10^9$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:trace} from Proposition~\ref{prop:base}]
First, $|\kappa|\le1$. Indeed
$\widehat B_i=\sum_j H_{ij}B_j$ satisfies
$\sum_i \widehat B_i^2=\sum_j B_j^2\preceq4I$ by orthogonality of $H$.
Cauchy--Schwarz on the four pairs $A_i X,X\widehat B_i$ gives
the claim. Thus $F_B\ge-4$, using $s<6$ and $p_B\ge0$.

In Theorem~\ref{thm:scalar} take $r=4$ and $\delta=1-2/10^7$.
Write the nodes and signs as $t_h,\eps_h$ and normalize
$\sum_h t_h^4=1$. Make the direct sum of one copy of the
array in Proposition~\ref{prop:base} for each term, interchanging
Alice and Bob for each negative sign. Combine the output projections
by label. In summand $h$ use $t_h D$, so the new Schmidt matrix
is $\bigoplus_h t_h^2 X$ and has squared norm one.

For a word of length $k$ the new difference of traces is the old
difference multiplied by $\sum_h\eps_h t_h^k$. The factor vanishes
for $k\le m$ except possibly at $k=4$, where the old difference
vanishes. The correlation and both bonuses are weighted sums
with weights $t_h^4$, with bonuses interchanged in the negative
summands. The total weight $\theta$ of the negative summands is at most $10^{-7}$
by \eqref{eq:bias}. Consequently the new one-sided excess is
\[
 (1-\theta)F_A+\theta F_B>
 (1-10^{-7})\,95598/10^9-4\cdot10^{-7}>95/10^6 .
\]
The total input dimension is $O(m^9)$. To increase it by any
integer, extend the Schmidt matrix by zeros and take further
direct sums of isometries and label projections. Nothing changes
in the scores or the positive-length moments. This proves both
claims.
\end{proof}

\section{The fourth-order example}\label{sec:data}

\subsection{Averaging the settings}
Let $\mathcal G$ be the group of signed permutation matrices of
size four with product of the four signs equal to $1$. It has
$24\cdot8=192$ elements. For $P\in\mathcal G$, the matrix
$Q=HPH$ is again in $\mathcal G$. To see this, the columns
of $2H$, together with their negatives, are precisely the
sign vectors with product $-1$. The matrices $P$ permute these
vectors and preserve opposite pairs. Thus $Q$ is a signed
permutation. The vector $H(1,1,1,1)^\top$ is all ones.
The all-ones vector and its negative are fixed by $H$ and every
balanced sign vector is negated by $H$. Consequently
$Q(1,1,1,1)^\top$ has product $1$. Conjugation by $H$ is an
involution, so $Q$ runs through the group once.

Write $(PA)_i=e_i A_{\pi(i)}$ and $(QB)_k=h_k B_{\sigma(k)}$.
From $PSQ^\top=S$ we get
\[
 S_{\pi(i),\sigma(k)}=e_i h_k S_{ik}.
\]
For Alice take the new setting $i$ to be $U_{\pi(i)}$ and the new
projection at $(k,t)$ to be the old one at $(\sigma(k),h_k t)$.
The contractions become $PA$. Use $QB$ for Bob, with any of the
isometric realizations given after \eqref{eq:bonus}. These changes
preserve $\kappa$ and $p_A$. For the latter, the mean $K$ is
unchanged and the sign of the projection difference in
\eqref{eq:bonus} cancels the sign on the contraction.

Apply this averaging to traces of words of length four. Denote $D$
by the symbol $0$, using $1,\ldots,4$ for the other letters. If two
of the four nonzero symbols occur with counts of different parity,
flipping their signs makes the average zero. Otherwise all signs
cancel. The sign changes kill $536$ of the $625$ words. Besides the
common $\Tr D^4$ the possible patterns, up to
cyclic shifts, reversal and renaming, are
\begin{equation}\label{eq:patterns}
 1100,\qquad 1010,\qquad 1111,\qquad 1122,\qquad 1212,\qquad 1234 .
\end{equation}
Reversal preserves the trace since the letters are symmetric.
The six multiplicities in \eqref{eq:patterns} are
$16,8,4,24,12,24$. For each pattern sum the traces over all assignments of distinct
indices to distinct nonzero symbols. The group average is this sum
divided by the number of assignments. Let $m(A,D)$ be the vector of
the six sums in the displayed order. To compute it one may replace
each nonzero letter by $A_iD$, keeping $0$ equal to $D$.
This follows by cyclically moving the factors $D^{1/2}$ around
the trace.

\subsection{Exact arithmetic}
For each of the seven inputs in Appendix~\ref{sec:inputs} let $d_0$
be its positive integer diagonal vector, $D_0=\diag(d_0)$,
$x_a=(d_0)_a^2$ and $N=\sum_a x_a^2$. Take
$D=N^{-1/4}D_0$ and $X=D^2$. Alice uses four positive output
labels, one coordinate for each position in $\R^4$.
Her four isometries $U_i$ have the columns specified in the
appendix. Bob's four contractions are $B_j=b_j/q$ with
$q=10^8$. All $qI\pm b_j$ have positive leading principal minors.
The following formulas state the arithmetic test in detail.

Clear a common positive denominator $c$ of the $U_i$, writing
$u_i=c U_i$. Put
\[
 a_i=u_i^\top\diag(S_{i1},\ldots,S_{i4})u_i,\quad
 R=\sum_i u_i,\quad v_j=(R_{ja}x_a)_a,\quad Y=\diag(x).
\]
Here $v_j$ is viewed as a column. Define integers
\begin{align*}
 k_0&=4\sum_{ij}S_{ij}\Tr(a_iY b_jY),\\
 p_0&=\sum_j v_j^\top(qI+b_j)v_j,\qquad
 n_0=32c^2qN.
\end{align*}
Then $(\kappa,p_A)=(k_0,p_0)/n_0$ by \eqref{eq:bonus}.
For the trace terms let $C=c^2q$. Compute the differences of the
six sums using $q a_i D_0$ and $c^2 b_i D_0$ for nonzero letters
and $D_0$ for zeros. Multiply the first two differences by $C^2$
to account for their two zeros, obtaining a vector $z$ with
\[
 m(A,D)-m(B,D)=z/(C^4 N).
\]
Form the integer column
\begin{equation}\label{eq:column}
  (n_0 C^3,\ 32 z^\top,\ k_0 C^3,\ p_0 C^3)^\top .
\end{equation}
Call its entries $n_h,z_{1h}',\ldots,z_{6h}',k_h,p_h$ for input
$h$. Thus dividing a column by its first entry gives one,
the six trace differences, $\kappa$ and $p_A$.

\par\penalty-400\relax
\begin{lemma}\label{lem:calc}
Let $Z=(z'_{ih})$ and take the seven signed maximal minors
$w_h=(-1)^{h-1}\det Z_{\widehat h}$, deleting column $h$.
Change their common sign if necessary to make $w_1>0$. All $w_h$
are positive. With
\[
 T=\sum_h w_h n_h,\qquad K_0=\sum_h w_h k_h,\qquad
 P_0=\sum_h w_h p_h ,
\]
we have $P_0\ge0$ and, for $s_+=51970425/10^7$,
\begin{equation}\label{eq:rational}
 K_0/T+\frac{8P_0}{T(s_+-1)}-s_+/2>95598/10^9 .
\end{equation}
\end{lemma}

\begin{proof}
The determinant calculation gives the following weights
$\lambda_h=w_h n_h/T$, rounded down as indicated.
\begin{center}
\begin{tabular}{crr}
\toprule
$h$ & Input dimension & $\lfloor10^{12}\lambda_h\rfloor$\\
\midrule
1&3& 18306370731\\
2&3&188493485723\\
3&2&   815063523\\
4&3&324481782799\\
5&2& 32180107668\\
6&3&358611693715\\
7&3& 77111495837\\
\bottomrule
\end{tabular}
\end{center}
For an integer-only comparison put $a=51970425$, $b=10^7$ and
\begin{align*}
 L&=(2bK_0-aT)(a-b)+16b^2P_0,\\
 M&=2bT(a-b).
\end{align*}
One gets $T>0$, $P_0\ge0$ and
$\lfloor 10^{12} L/M\rfloor=95598815$.
Here $L/M$ is the left side of \eqref{eq:rational}.

Multiply each reflection by its squared vector length before
forming products. Choose $c$ to be the least common multiple of
the four products of squared lengths. Check orthogonality by
$u_i^\top u_i=c^2 I$. For each $qI\pm b_j$, check symmetry and
a positive first pivot, replacing the remaining entries by
$M_{11}M_{ij}-M_{i1}M_{1j}$ until the matrix is exhausted.
For the determinants start with $d=1$. At each elimination
step in a square matrix $M$ of size greater than one, put
$p=M_{11}$. Replace the matrix by
\[
 \left((pM_{ij}-M_{i1}M_{1j})/d\right)_{i,j>1}
\]
and set $d=p$. All divisors are nonzero and the divisions are exact.
The last entry gives the determinant. Check $Zw=0$ directly.
A separate rational calculation applies reflections to columns in
reverse order, averages all $625$ words and solves for the weights.
It gives the same floors.
\end{proof}

\enlargethispage{1\baselineskip}
\begin{proof}[Proof of Proposition~\ref{prop:base}]
Use the direct sum of the seven examples, each with its $192$
group images. On every image of example $h$ multiply $D$ by
$(\lambda_h/192)^{1/4}$. The squared norm of the resulting
Schmidt matrix is $\sum_h\lambda_h=1$ and its size is
$192\cdot19=3648$. The six weighted differences in
\eqref{eq:patterns} vanish by $Zw=0$. Thus every fourth-order
trace agrees. Both $\kappa$ and $p_A$ use the same weights.
The polynomial of \eqref{eq:status} is positive at $s_+>5$,
so $s<s_+$. Using $P_0\ge0$, replacement of $s$ by $s_+$ lowers
$F_A$. Now \eqref{eq:rational} gives the strict bound.
\end{proof}

\clearpage
\section*{Verification and scope}
Run both checks with Python 3.10 or newer in the
\href{https://github.com/nazeeh111/open-physics/tree/094085454f0f1752bcbf708c636161775b4822d5/problems/two-copy-cloning/checks}{data archive at revision 0940854}
containing \texttt{moments.json}. The program \texttt{moments.py} checks the
six sums by integer arithmetic. The independent program
\texttt{moments\_cross.py} enumerates the ordered words and uses
exact fractions. Both use only the standard library and require
no arguments. A third program, \texttt{moments\_source.py}, compares
the printed data to the inputs of both the Python and Lean checks.

The \href{https://github.com/nazeeh111/open-physics/tree/094085454f0f1752bcbf708c636161775b4822d5/problems/two-copy-cloning/lean/Cloning}{Lean 4 files} verify the finite integer test from the seven
inputs, as well as the direct-sum calculation with integer scales
for abstract input moments and a given score margin. The dimension
estimate, the quadrature step and the interpretation of the
integer tests as statements about the operators are written proofs.
Lean takes a product in place of the least common multiple for $c$.
Replacing $c$ by $vc$ multiplies the entire column
\eqref{eq:column} by $v^8$. A positive rescaling of a column is
absorbed by the inverse rescaling of its weight, preserving the
normalized mixture.

\appendix
\section{Inputs for the fourth-order comparison}\label{sec:inputs}

The seven records below contain all data needed for
Lemma~\ref{lem:calc}. The line beginning with the record number
gives $d_0$. Its length $n$ is the input dimension.
The next four lines specify $U_i$ in increasing order of $i$.
Each initial string gives the column signs. The remaining integers
give the unpadded coordinate lists of $n$ vectors of length four,
of successive list lengths $4,3,\ldots,5-n$. Prepend $j-1$
zeros to list $j$ to form $v_j$. For
$R_v=I-2vv^\top/(v^\top v)$ take the first $n$ columns of
\[
 R_{v_1}\cdots R_{v_n}
\]
and multiply by the specified signs. The four lines marked
\texttt{B} give the upper triangles of $b_1,\ldots,b_4$ in row
order, including the diagonal. Reflect across the diagonal and
divide by $10^8$ to obtain Bob's contractions.

\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
1  81153241 85056642 45502018
++- -127338851 71402002 49496115 -41285299 -152299120 -70839135 -47398512 118209607 98328074
++- -135118392 75712984 42368806 -35201234 -164180170 -63860068 -42459364 199670608 8109864
+++ -135264929 59562529 62853030 -35470926 -148386629 -76140809 -43142917 -198857816 -15070906
++- -140277119 71772648 49613471 -27657625 -156630224 -73594684 -37105797 132777143 -94475705
B   44120193 22131426 69731992 91234755 -27617642 12981962
B   80912806 -45947554 -36632492 -10607046 -88183401 29694237
B   99058449 -1953859 -6589685 95945434 -13674623 53880274
B   -44579139 80040077 37699009 55200123 -16615075 53146161
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
2  31102905 83867866 83916533
++- -100002991 56442004 56183125 -60479391 -174773549 3755001 -66293411 181888548 57395694
++- -100009449 19718485 67993558 -70626180 -187657325 -20033003 -43759253 175224406 65888456
++- -100009557 68151229 19603058 -70506241 -172687574 6965631 -68322738 197469990 22351759
++- -100005227 -68342099 -68087849 26332533 -154695628 23867506 -80241700 161781636 78632242
B   85659776 42955303 -28587482 -90061613 -6614163 -95598160
B   89929466 18200702 -39767135 67105452 71872054 -57034921
B   89885434 43795473 -1601433 -89631881 6934111 99746443
B   99999716 131455 197146 38446265 -92313958 -38445984
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
3  38696509 99434657
--  189250634 -31942145 29198164 -12707908 111494052 -71731984 68719788
--  180025289 -8324344 54813271 -22850904 104320631 -75585162 65331581
--  119433163 -40991743 -73047165 -51050376 128815844 6772991 95518447
--  120713494 -33058801 53960496 74607853 124113257 -96788565 -7108065
B   99999997 0 99999997
B   -33835644 -94056885 33707916
B   99999997 0 99999997
B   99999997 0 99999997
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
4  30577091 83913440 83897096
++- -100000021 56098085 56122622 -60854385 -175058977 3477592 -65985273 181999531 57237024
++- -100000064 19395907 67803308 -70897886 -187840241 -20174832 -43325145 175371532 65720105
++- -100000065 67785091 19399276 -70914382 -173032852 6682829 -67981926 197546095 22017252
++- -100000036 -68286103 -68318470 25876532 -154492183 24040958 -80328291 161381924 78944661
B   87413208 40416755 -26933555 -91283887 -5808379 -96129318
B   91086146 17118902 -37553383 67123429 72120648 -58209578
B   91074432 41272590 -1421474 -90848050 6573020 99773615
B   99999986 25935 38835 38313472 -92369240 -38313461
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
5  38293402 99458039
--  189581970 -30836440 29124820 -13263838 111026726 -71718384 68810498
--  179716483 -9143700 55448591 -22070994 104444697 -75798038 65076126
--  115885628 -39790116 -75733130 -49283736 128547231 9562630 95360430
--  117028898 -31847582 52073813 77356746 123718104 -96636035 -9946273
B   99999997 0 99999997
B   -28617061 -95719151 28352189
B   99999997 0 99999997
B   99999997 0 99999997
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
6  82602770 82601830 51232704
++- -100559322 70709245 70709466 -247531 -150436701 -50433516 70089940 132947618 94416389
--- 100201987 71505359 69906377 -203462 151058650 49127179 70565818 194426600 32918340
--+ 100199354 69905064 71506657 -200830 149126460 51056756 70567688 -194195397 -33574203
--- 100245355 70709269 70709490 554231 149153342 49156839 71885702 134080174 -94013519
B   -3986802 -127355 99673523 99999841 122073 4460841
B   99999948 -71136 68205 -3943775 99660203 4446835
B   99999957 -64817 62132 -4055460 99744804 4387271
B   -4068647 -125776 99735998 99999845 120540 4416266
\end{verbatim}
\end{minipage}\par}
\medskip\noindent
{\fontsize{8.0}{9.5}\selectfont
\begin{minipage}{\linewidth}
\begin{verbatim}
7  82602123 82601930 51234995
++- -100425336 70712002 70707875 -167876 -149972182 -49962039 70757160 133368414 94268494
--- 100172764 70790874 70629962 -175662 150437036 49738607 70584534 194282148 33329815
--+ 100171493 70632068 70788779 -174377 149734959 50439388 70585423 -194336248 -33176380
--- 100166756 70712005 70707880 424450 149735212 49739559 71080131 133568898 -94197288
B   -1365641 101538 99575097 99999895 -99745 2183812
B   99999747 159160 -156405 -1324932 99571173 2152226
B   99999722 167097 -164119 -1395851 99588904 2185836
B   -1416543 103516 99588270 99999891 -101650 2207037
\end{verbatim}
\end{minipage}\par}

\section*{Acknowledgments}
The four-setting criterion used here builds on Liuning Peng's
reductions. The prior benchmark and bound are credited in
Section~\ref{sec:game}. The author used an AI assistant in developing
the proof, searching for examples, checking the computations,
formalizing steps and preparing the manuscript. Two independent
AI-assisted checks covered the quadrature argument and the separate
reconstruction of the array from the printed inputs.

\end{document}